\pdfoutput=1

\documentclass[11pt,letterpaper]{article}
\PassOptionsToPackage{hyphens}{url}
\usepackage{researchpreprint}
\RequirePackage{amsmath,amssymb,graphicx,booktabs,microtype,xcolor}
\newcommand{\preprinttitle}[3]{%
  \begingroup\centering
  {\LARGE\rmfamily\bfseries\color{ResearchInk}#1\par}
  \vspace{6pt}{\large #2\par}
  \vspace{2pt}{\small #3\par}
  \vspace{6pt}
  \endgroup}
\usepackage{mathtools,amsthm,array}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{floorleftbigg}{230A}
\pdfglyphtounicode{floorrightbigg}{230B}
\pdfglyphtounicode{floorleftBig}{230A}
\pdfglyphtounicode{floorrightBig}{230B}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{radicalbig}{221A}
\pdfglyphtounicode{radicalBig}{221A}
\pdfglyphtounicode{circleplusdisplay}{2A01}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{logicalordisplay}{22C1}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\E}{\mathsf{E}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\NTIME}{\mathsf{NTIME}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\PrOp}{\Pr}
\newcommand{\Eop}{\mathbb{E}}
\newcommand{\Enc}{\operatorname{Enc}}
\newcommand{\Just}{\operatorname{Just}}
\newcommand{\SYM}{\mathsf{SYM}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\rev}{\operatorname{rev}}
\newcommand{\slot}{\operatorname{slot}}

\hypersetup{
  pdftitle={Almost-Everywhere Average-Case Lower Bounds for Unrestricted Binary Circuits from Sparse Exact Counting},
  pdfauthor={Zachary A. Hampton and Bilal Khan}
}

\begin{document}
\preprinttitle{Almost-Everywhere Average-Case Lower Bounds\\for Unrestricted Binary Circuits\\from Sparse Exact Counting}
  {Zachary A. Hampton and Bilal Khan}
  {School of Computer Science and Engineering, California State University, San Bernardino\\
   \{Zachary.Hampton, Bilal.Khan\}@csusb.edu}

\begin{abstract}
Assume that for some constants $C_0>0$ and $D\ge 5$, a deterministic algorithm counts the satisfying
assignments of every 3-CNF with $v\ge2$ variables and at most $Dv$ clauses in time
$O(2^{C_0 v/\sqrt{\log_2 v}})$. We construct one language $L^*\in\mathsf{E}^{\mathsf{NP}}$ and a constant $c>0$
such that, for every sufficiently large $N$ and every $N^{-1/3}\le\gamma<1/2$, each unrestricted
binary Boolean circuit of size at most $c\gamma^2 N\sqrt{\log_2 N}$ agrees with $L^*$ on less than a
$1/2+\gamma$ fraction of the $N$-bit inputs. This size bound is superlinear precisely when
$\gamma^2\sqrt{\log_2 N}\to\infty$.

A smooth probabilistically checkable proof and a constructive nondeterministic time hierarchy give
constant-error hardness at every sufficiently large length. The verifier has $9h$-bit proof
addresses and uses $O(h(\log h)^{0.303})$ binary gates per branch. Taking the XOR on disjoint blocks
of lengths $\lfloor N/(i(i+1))\rfloor$ makes the language independent of the target bias. An
appendix extends the argument to two larger gate bases under separate counting assumptions.

Lean 4 checks the finite amplification argument given the hardcore distributions and their
correlation bounds, along with several arithmetic lemmas. The verifier, hierarchy transfer and
construction of the hardcore distributions are proved in prose.
\end{abstract}

\section{Introduction}

How accurately can a small Boolean circuit predict a fixed language on a uniform input?
We allow arbitrary depth and fan-out, and count every gate that applies a Boolean function of two inputs.
\citet[Theorem~1.1 and Corollary~1.4]{OpenAIETH2026} derives an
$\Omega(N\sqrt{\log N})$ lower bound for exact computation of a language in $\E^{\NP}$
at infinitely many lengths from a fast exact counter.
We ask for hardness on a fraction of inputs at \emph{every} sufficiently large length.
We treat the required running time of the counter as an explicit assumption throughout.

\begin{theorem}[Uniform-input prediction by binary circuits]
\label{thm:main-b2}
Under the sparse counting hypothesis in Definition~\ref{def:sparse-count}, there are a language
$L^*\in\E^{\NP}$ and $c>0$ such that for every sufficiently large $N$, every
$\gamma\in[N^{-1/3},1/2)$ and every $B_2$-circuit $C$ on $N$ inputs,
\[
 |C|\le c\gamma^2 N\sqrt{\log_2 N}
 \quad\Longrightarrow\quad
 \PrOp_{x\sim U_N}[C(x)=L^*_N(x)]<\tfrac12+\gamma .
\]
\end{theorem}

Here $\gamma$ is excess agreement over a fair guess. Signed correlation is twice this excess.
For example, $\gamma=(\log_2 N)^{-\alpha}$ with $0<\alpha<1/4$ gives the superlinear
size bound $cN(\log_2 N)^{1/2-2\alpha}$. At $\gamma=N^{-1/3}$ the bound is
$cN^{1/3}\sqrt{\log_2 N}$. The language and the starting length are independent of $\gamma$.

\paragraph{How the proof works.}
The first step turns approximation of a proof table into a decision procedure.
Section~\ref{sec:pcp} gives a verifier with perfect completeness whose queries hit any one
bit with probability at most a constant times its uniform mass, counting multiplicities.
Consequently a circuit approximating a correct proof on most addresses still passes with
high probability. The verifier draws a branch from a polynomial-size list and then uses
uniform random bits. Fixing the branch leaves a small circuit for computing the addresses
and testing the answers. This split lets the counting algorithm compute the acceptance
probability by summing over branches.

In Section~\ref{sec:stage1} a nondeterministic machine guesses a small circuit and tests
its acceptance probability. A constructive time hierarchy supplies a yes-instance that
the machine misses at every sufficiently large scale. Reading a canonical proof of that
instance defines a language with constant prediction error against small circuits.

Section~\ref{sec:stage2} amplifies this error by XOR. Dividing the input into $k$ equal
parts would leave only $N/k$ bits per part. Instead, block $i$ has about $N/i^2$ bits.
The chance that it is the first block sampled from a hardcore distribution decreases
geometrically in $i$, so we can tolerate a prediction advantage growing linearly in $i$.
Its square offsets the decrease in block length. Section~\ref{sec:lean} states the scope
of the formal verification. Appendix~\ref{app:extended} gives the additional counting
assumptions and a comparison with \citet{WuWang2026}.

\section{Conventions and counting assumption}
\label{sec:hypotheses}

Write $\log=\log_2$ and $[a]=\{0,\ldots,a-1\}$. Strings are indexed from zero unless
otherwise indicated. The distribution $U_m$ is uniform on $\{0,1\}^m$.
Relative Hamming distance is $\Delta_{\rm bit}$ on bit strings and $\Delta_{\rm sym}$ on
field vectors. Distance to a set is the minimum relative distance, taken to be one for the
empty set. The class $\E^{\NP}$ consists of languages decidable in deterministic time
$2^{O(n)}$ with an $\NP$ oracle on inputs of length $n$.

A $B_2$-circuit is an acyclic graph with input and constant wires, arbitrary two-input
Boolean gates and a designated output wire. Its size is the number of gates. We also use
circuits with several output wires for the verifier. Wires may be reused freely.
A 3-CNF has clauses of width at most three. Repeating a literal pads a nonempty short
clause to width three. We count assignments on \emph{all} declared variables, including
those absent from the clauses.

\begin{definition}[Sparse exact counting hypothesis]
\label{def:sparse-count}
For fixed $C_0>0$ and $D\ge5$, the hypothesis $\mathsf H_{\rm sp}(C_0,D)$ asserts that a
single deterministic algorithm counts satisfying assignments of 3-CNFs with $v\ge2$
variables and at most $Dv$ clauses in time $O(2^{C_0v/\sqrt{\log v}})$.
Theorem~\ref{thm:main-b2} assumes this for some such pair.
\end{definition}

Time is measured in bit operations on a multitape machine or a random-access Turing
machine as in \citet[Section~2.2]{Ren2025}. Polynomial factors in $v$ at bounded
density can be absorbed by increasing $C_0$. The hypothesis isolates the sparse rate in
\citet[Theorem~1.1]{OpenAIETH2026}. Only this sparse
counting assumption is needed for Theorem~\ref{thm:main-b2}.

\paragraph{External ingredients for verification.}
We record the forms needed in the proof.
\begin{enumerate}
 \item The bitonic sorting network of \citet{Batcher1968} sorts $2^h$ keys in
 $h(h+1)/2$ layers of disjoint comparisons.
 \item The line-point low-degree test of \citet{FriedlSudan1995}, in the form of
 \citet[Theorem~1.2]{HKSS2023}, has a universal constant $C_{\rm FS}$.
 Suppose $q>C_{\rm FS}\Delta$. Let $T\colon\F_q^a\to\F_q$ be a table and assign
 each affine line a univariate polynomial of degree at most $\Delta$. If the table
 and line polynomial disagree with probability at most $\xi$ on a uniform line and
 a uniform point on it, where $0<\xi<0.01$, then some polynomial of total degree at most
 $\Delta$ differs from $T$ on at most $4\xi$ of the points.
 \item For the pair relation $(D,W)$ with $D$ a Boolean circuit and $D(W)=1$,
 \citet[Definition~1.9 and Theorem~1.12]{Paradise2020} gives a proof of proximity
 (PCPP) with a polynomial-time canonical prover, perfect completeness, logarithmic
 randomness and constantly many bit queries. For some fixed $\alpha>0$, every proof
 incurs rejection probability at least $\alpha$ times the distance from $W$ to the
 satisfying inputs of $D$. We use this consequence of strong soundness and supply
 our own query balancing. See also \citet{BGHSV2006} for the robust composition framework.
 \item For $a\ge2$, the Margulis--Gabber--Galil graph on $\Z_a^2$ has the eight ports
 \[
 (x\pm 2y,y),\quad (x\pm(2y+1),y),\quad
 (x,y\pm2x),\quad (x,y\pm(2x+1))\pmod a .
 \]
 The second largest eigenvalue of its normalized adjacency matrix is at most
 $5\sqrt2/8<9/10$ \citep[Construction~8.1 and Theorem~8.2]{HLW2006}.
 Indeed $50\cdot100<81\cdot64$. Each port is a permutation, and opposite ports
 are inverses. Loops and parallel edges retain their multiplicities.
\end{enumerate}
\section{Two-level smooth witness verification}
\label{sec:pcp}

A proof here is a table of bits. Its address length, the cost of computing the
addresses and the probability of reading each bit will all matter in the reduction.

\begin{theorem}[Two-level smooth witness verification]
\label{thm:pcp}
Fix a multitape nondeterministic machine deciding $H$ on inputs of length $h^4$
in time $O(2^{\lfloor3h/4\rfloor})$. There exist a threshold $h_0\ge16$, positive
constants $q_W,q_\pi\in\N$, $q=q_W+q_\pi$, $\kappa=16q+24$, a rational $s\in(0,1)$
and explicit verifiers $V_h$ with the following properties for $h\ge h_0$ and
$x\in\{0,1\}^{h^4}$. Only the threshold and the implicit construction costs need
depend on the machine.
\begin{enumerate}
 \item A proof is a Boolean function on $m=Kh$ bits, with $K=9$. From $x$ and
 any accepting choice string $w$ of the normalized machine below one can
 deterministically produce a canonical proof $\Pi^*(x,w)$ in $2^{O(h)}$ time.
 \item In $\operatorname{poly}(h)$ time one can list a disjoint union of branch sets
 $\Sigma_1,\Sigma_2,\Sigma_3$ given $x$. Choose a branch $\sigma$ with weight
 $1/(2|\Sigma_1|)$ in the first set and $1/(4|\Sigma_j|)$ in set $j=2,3$.
 Independently draw $r\sim U_R$ with $R=14h+O(\log h)$ depending only on $h$.
 Make $q_\sigma\le q$ nonadaptive proof queries $Q_i(\sigma,r)$.
 \item For $x\in H$ the canonical proof passes every test. For $x\notin H$,
 every $\Pi$ has $\PrOp_{\sigma,r}[V_{h,\sigma}^{\Pi}(r)=1]\le s$.
 \item For any proof address $a$, aggregate smoothness means
 \[
 \sum_{i=1}^{q}\PrOp_{\sigma,r}\big[i\le q_\sigma,\ Q_i(\sigma,r)=a\big]
 \le\kappa 2^{-m}.
 \]
 For any tables $C,\Pi$, summing over addresses where they disagree gives
 \[
 \PrOp_{\sigma,r}[V_{h,\sigma}^C(r)\ne V_{h,\sigma}^\Pi(r)]
 \le\kappa\PrOp_{a\sim U_m}[C(a)\ne\Pi(a)].
 \]
 \item Given $x,\sigma$, one can construct in $\operatorname{poly}(h)$ time a
 $B_2$-circuit $A_{x,\sigma}$ outputting the addresses from $r$ alone and the
 decision from $r$ and the $q_\sigma$ answer bits. Its size is
 \[
 O\big(h(\log h)^{\log_8 15-1}\big)=O\big(h(\log h)^{0.303}\big)
 =o\left(\frac{h\sqrt{\log h}}{\log\log h}\right).
 \]
\end{enumerate}
\end{theorem}

The proof occupies Sections~\ref{subsec:3cnf}--\ref{subsec:f16}. We first arrange
that every access in a computation transcript uses one of a few fixed shifts.
We then test polynomial identities through a table with uniform point marginals.
Finally we reduce the number of queries to a constant and balance their frequencies.

\subsection{Modular tape positions and shifted identifiers}
\label{subsec:3cnf}

Use one read-only input tape and $k$ two-way infinite work tapes over fixed finite
alphabets. A constant number of binary steps suffices to simulate each original step.
Make the accepting and rejecting states absorbing and send invalid choices to rejection.
The normalized machine $M_H$ reads one choice bit at each step, ignoring it when
unneeded. We inspect the state after exactly $T=2^h$ steps. This external horizon
covers every computation for $h\ge h_{\rm norm}$, where $h_{\rm norm}$ is a
machine-dependent constant. Take $h_0\ge\max(16,h_{\rm norm})$, increasing it below
as needed. Write $d=h^4$. We have $d\le T$ at $h=16$ and thereafter since
$(1+1/h)^4<2$.

At time $0\le t<T$, store each head position as an $(h+1)$-bit unsigned integer
in $\Z_{2T}$. For $r=0,\ldots,k$, let $\Delta_{r,t}\in\{-1,0,1\}$ be the move and put
\[
 p_{r,0}=T/2,\qquad p'_{r,t}=(p_{r,t}+\Delta_{r,t})\bmod 2T,\qquad
 D_{r,t}=\sum_{i<t}\Delta_{r,i}.
\]
Continuity from step to step implies $p_{r,t}=(T/2+D_{r,t})\bmod 2T$.

\begin{lemma}[Tape positions and input reads]
\label{lem:modular-tape}
For $h\ge16$, two stored positions on the same tape in a run coincide exactly when
the true cells coincide. On the input tape, $j=(p_{0,t}-T/2)\bmod 2T$ satisfies $j<d$
exactly when $0\le D_{0,t}<d$, and then $j=D_{0,t}$.
\end{lemma}

\begin{proof}
For $t'\le t<T$, $|D_{r,t}-D_{r,t'}|\le t-t'<2T$, so equality modulo $2T$
implies equality over the integers. A negative displacement is at least $-(T-1)$
and gives $j\ge T+1>d$. A nonnegative displacement is below $T$ and gives its
own unsigned value.
\end{proof}

\begin{lemma}[Shift-structured 3-CNF]
\label{lem:3cnf}
There is a fixed integer $C_{\rm cnf}\ge1$ such that for $h\ge h_0$, with
$b_y=\lceil\log(C_{\rm cnf}h^4)\rceil$ and $B=2^{b_y}$, we can specify a 3-CNF
$\Psi_{x,h}$ on variables $X(\alpha,\beta)$, $\alpha\in\{0,1\}^h$, $\beta\in[B]$.
There is one clause per $(\alpha,\gamma)\in\{0,1\}^h\times[B]$, of the form
\[
 \bigvee_{i=1}^3
 \big(X(\alpha\oplus S_i(\gamma),B_i(\gamma))\oplus c_i(\gamma)\big).
\]
The shifts lie in $\{0^h,e_0,\ldots,e_{h-1}\}$, where $e_j$ flips bit $j$.
The local indices $B_i(\gamma)$ and shifts are independent of $x$.
Only $d$ unit-clause types per vertex use $x$ in their signs $c_i$.
All these tables can be built in $\operatorname{poly}(h)$ time.
The formula is satisfiable exactly when $x\in H$. From $x,w$ as in
Theorem~\ref{thm:pcp} one can construct a satisfying assignment in
$2^h\operatorname{poly}(h)$ time.
\end{lemma}

\begin{proof}
We describe a common list of variables and constraints for every vertex $\alpha$.

\emph{Identifiers.}
Give $\alpha$ a local $h$-bit string $\id(\alpha)$, with bit zero least significant.
For each $j\in[h]$ impose
$\id(\alpha\oplus e_j)=\id(\alpha)\oplus e_j$
using two clauses per bit. Induction on Hamming weight gives
$\id(\alpha)=\alpha\oplus c$ for the single offset $c=\id(0^h)$.
Thus identifiers permute the times $0,\ldots,T-1$ and commute with all edge flips.

\emph{Local transition.}
At time $t=\id(\alpha)$ store the old and new states $q_t,q'_t$, the choice bit
and the old and new positions, symbols and moves for all tapes. Enforce legal symbol
and state encodings and the transition table by a fixed circuit. The input symbols
are zero, one and blank, with the input starting at displacement zero. Check all
modular additions above. Require the start state and initial positions when $t=0$
and $q'_t=q_{\rm acc}$ when $t=T-1$. These tests take $O(h)$ gates.

Compute $j$ from Lemma~\ref{lem:modular-tape} and compare it with $d$ as an unsigned
$(h+1)$-bit integer. Set $\ell_d=\lceil\log d\rceil$. A complete multiplexer on
$2^{\ell_d}<2d$ leaves uses the low $\ell_d$ bits of $j$. Unit clauses fix the first
$d$ leaves to the bits of $x$ and all remaining leaves to zero. Require the input
read to equal the selected bit if $j<d$ and to equal blank otherwise.
This costs $O(h^4)$ gates. All local circuits are encoded by their gate truth tables
with one variable per gate and at most four clauses per binary gate. Enforce required
outputs by unit clauses. These local tests use only zero shifts.

\emph{Sorting by identifier.}
For $s=1,\ldots,h$ and, within each $s$, for $r=s-1,\ldots,0$, make one comparison
layer. For a record $A(\alpha)$ of width $W=O(h)$, first copy
$A(\alpha\oplus e_r)$ to local variables using $2W$ clauses. Put
$\mathrm{dir}=\id(\alpha)_s$ for $s<h$ and zero for $s=h$.
Keep the smaller record when $\id(\alpha)_r\oplus\mathrm{dir}=0$ and the larger one
otherwise. Compare by key, moving the entire payload with the key. The two ends have
opposite choices and all keys in each sort below are distinct. In identifier order
this is Batcher's bitonic sorter \citep{Batcher1968}. At stage $s$ adjacent
oppositely sorted halves merge in blocks of length $2^s$, with direction alternating
between successive blocks. The final direction is increasing. Each layer costs
$O(h)$ per vertex, hence each network costs $O(h^3)$ per vertex.

Use one network to sort the records
$((t+1)\bmod T,q'_t,p'_{0,t},\ldots,p'_{k,t})$ by the first coordinate.
At every identifier $t'>0$ require the delivered state and positions to agree
with the old state and positions stored there. Ignore the wraparound record at zero.
This enforces time continuity, so Lemma~\ref{lem:modular-tape} applies.

For each work tape $r$, sort $(p_{r,t},t,a_{r,t},a'_{r,t})$ by $(p_{r,t},t)$,
where $a,a'$ are the symbols read and written. Denote the sorted record at
identifier $u$ by $S_r(u)$. Sort $((u+1)\bmod T,S_r(u))$ by the first coordinate
in a second network, retaining the original sorted records. At $u=0$ require a
blank read. At $u>0$ require the preceding record's write as the read if the
positions match, and blank otherwise. Visits to each actual cell are consecutive
in increasing time, so this enforces exactly the memory rule for a blank initial tape.

The $2k+1$ networks and all local constraints use $O(h^4)$ variables and clauses
per vertex. Choose $C_{\rm cnf}$ to cover both counts. Fill unused variable slots
with dummies and remaining clauses with copies of an identifier clause. All short
clauses can repeat literals. No clause type depends on the vertex itself.
The checks recover an accepting run in identifier order. Conversely, take $c=0^h$,
record the run on $w$, evaluate every circuit and set unused bits to zero.
The tables are generated once per $h,x$. Each layer can be evaluated in
$2^h\operatorname{poly}(h)$ time even on tapes by splitting records according to
bit $r$, scanning paired streams and merging them back in identifier order.
\end{proof}
\subsection{A binary code for table entries and headers}
\label{subsec:justesen}

\begin{lemma}[Justesen code {\citep{Justesen1972}}]
\label{lem:justesen}
For every integer $N \ge 1$, let $s \ge 5$ be minimal with $s \cdot 2^{s-2} \ge N$, let $\F_{2^s}$
have canonical enumeration $\{\alpha_0, \dots, \alpha_{2^s-1}\}$, and define the $\F_2$-linear map
$\Just_N : \F_2^N \to \F_2^L$ ($L = 2 s \cdot 2^s$) by zero-padding $m \in \F_2^N$ to
$k_{\mathrm{RS}} = 2^{s-2}$ elements of $\F_{2^s}$, evaluating the resulting degree-$<
k_{\mathrm{RS}}$ polynomial $p$ at every $\alpha_i \in \F_{2^s}$ ($y_i := p(\alpha_i)$), and
concatenating $(y_i, \alpha_i y_i) \in \F_2^{2s}$. The code has the following properties.
\begin{enumerate}
  \item $L \le \max(320, 20 N)$ for all $N \ge 1$. In particular, the rate satisfies $N / L \ge 1/20$ for every $N \ge 16$.
  \item $\Just_N$ has minimum relative Hamming distance $\delta_{\mathrm{J}} \ge \frac{1}{40} = 0.025$.
  \item Its generator and parity-check matrices and a left inverse on codewords over $\F_2$ are
  deterministically constructible in $\operatorname{poly}(N)$ time.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), if $s = 5$ then $L = 320 \le 20 N$ for $N \ge 16$. If $s \ge 6$, minimality gives
$(s-1)2^{s-3} < N$, so $L/N < 16 \frac{s}{s-1} \le 19.2 < 20$. For (2), if $m \neq 0$ then $>
\frac{3}{4} 2^s$ indices satisfy $y_i \neq 0$, and the corresponding blocks $(y_i, \alpha_i y_i) \in
\F_2^{2s} \setminus \{0\}$ are pairwise distinct (since $y_i = y_j \neq 0$ and $\alpha_i y_i =
\alpha_j y_j$ imply $\alpha_i = \alpha_j$). At $\tau = 0.05$, binary entropy satisfies $2 H_2(0.05)
< 0.573 < 0.58$. For all $s \ge 5$, $2^{0.42 s} \ge 2^{2.1} > 4$, so at most $\sum_{j \le \lfloor
0.1 s \rfloor} \binom{2s}{j} \le 2^{2s H_2(0.05)} < \frac{1}{4} 2^s$ vectors in $\F_2^{2s}$ have
weight $< 0.05 \cdot 2s$. Thus $> \frac{1}{2} 2^s$ blocks have weight $\ge 0.05 \cdot 2s$, giving
total weight $> \frac{1}{40} L$. For (3) we can find an irreducible polynomial of degree $s$ by
trial division in
time polynomial in $2^s$, hence polynomial in $N$. Evaluating the code on the
standard basis gives its generator matrix. The distance bound implies injectivity,
so Gaussian elimination gives the remaining matrices. We only require efficient
decoding on valid codewords.
\end{proof}

\subsection{An algebraic outer verifier and a punctured plane}
\label{subsec:outer}

The outer verifier checks a single polynomial that stores a putative assignment
and all the quotients certifying that its clauses vanish. A punctured plane lets
us recover all the quotients in one test. We use the following parameters.
\begin{align*}
  b_H &:= b_y = \lceil \log_2(C_{\mathrm{cnf}} h^4) \rceil, & |H_0| = |H_y| &:= 2^{b_H} = \Theta(h^4), \\
  d_0 &:= \lceil h / b_H \rceil = \Theta(h / \log h), & b &:= 4 b_H, \qquad q_0 := 2^b = |H_0|^4 = \Theta(h^{16}), \\
  \Delta_f &:= (d_0 + 1)(|H_0| - 1), & \Delta_P &:= 3(|H_0| - 1)\Delta_f = O(h^9/\log h), \\
  \Delta_G &:= \Delta_P + d_0 + 1 = O(h^9/\log h), & \Delta_E &:= 3(|H_0| - 1)\Delta_G = O(h^{13}/\log h).
\end{align*}
Use $\F=\F_{q_0}=\F_2[X]/(g(X))$, taking the first monic irreducible $g$
of degree $b$ in lexicographic order. Exhaustive search takes $\operatorname{poly}(q_0)$
time. Let $H_y=H_0$ be the $\F_2$-linear subspace represented by polynomials of
degree below $b_H$. Identify $[B]$ with this subspace in binary order.
Write $a=d_0+2$ and $F=ab$, the bit length of a point of $\F^a$.
Since $h\le d_0 b_H<h+b_H$, we have $4h\le F<4h+12b_H$.
Also $q_0/\Delta_G=\Omega(h^7\log h)$ and
$\Delta_E/q_0=O(1/(h^3\log h))$. Increase $h_0$ so that
\begin{equation}
\label{eq:outer-thresholds}
 \frac{q_0}{\Delta_G}>\max(C_{\rm FS},1000),\qquad
 \frac{\Delta_E}{q_0}<0.01,\qquad q_0^{-a}\le 2^{-4h}<10^{-4}.
\end{equation}
We also have $a<q_0$, so we can take $a$ distinct tags
$I_{\rm bun}=\{\eta_*,\eta_0,\ldots,\eta_{d_0}\}$ in canonical order.
Write $L_\eta$ for their Lagrange basis polynomials, with
$L_\eta(\eta')=\mathbf 1_{\eta=\eta'}$ on the tags.

Identify $\{0,1\}^{d_0 b_H} \cong H_0^{d_0}$ linearly over $\F_2$ so bitwise XOR equals field
addition in $H_0^{d_0} \subset \F^{d_0}$. Embedding shifts $S_i(\gamma)$ into the first $h$ bits
creates $2^{d_0 b_H - h}$ independent copies of $\Psi_{x, h}$, satisfiable iff $x \in H$.
Interpolate $B_i(y), U_{i,1}(y), \dots, U_{i,d_0}(y), \bar{c}_i(y) \in \F[y]$ of degree $< |H_0|$
agreeing on $H_y$ with $B_i$, the shift coordinates $U_i$, and $\bar{c}_i(\gamma) := 1 + c_i(\gamma)
\in \{0, 1\}$ (only $\bar{c}_i$ depends on $x$). For any $f \in \F[y, z_1, \dots, z_{d_0}]$, define
\[
  P_f(y, z) \;:=\; \prod_{i=1}^{3} \Bigl(f\bigl(B_i(y),\, z + U_i(y)\bigr) + \bar{c}_i(y)\Bigr).
\]

On the grid the same expression makes sense for a function given only on the grid,
since each translated variable location belongs to it. In the following argument
the variable $X(\alpha,\beta)$ is indexed in the order $(\beta,\alpha)$,
including the extra vertex bits for the independent copies.

\begin{lemma}[Boolean rounding, quotient decomposition and bundling]
\label{lem:arith}
Let $Z_{H_y}(y) := \prod_{\eta \in H_y}(y - \eta)$ and $Z_{H_0}(t) := \prod_{\eta \in H_0}(t - \eta)$.
\begin{enumerate}
  \item \emph{Boolean rounding.} If any function $f : H_y \times H_0^{d_0} \to \F$ (not necessarily
  $\{0,1\}$-valued) satisfies $P_f(y, z) = 0$ on all of $H_y \times H_0^{d_0}$, then $x \in H$.
  \item \emph{Quotients and bundling.} If $x \in H$ with satisfying assignment $X^*$ on the
  replicated grid, let $f \in \F[y, z]$ be its low-degree extension ($\deg_y, \deg_{z_j} < |H_0|$,
  total degree $\le \Delta_f$). Then $\deg_{\mathrm{tot}}(P_f) \le \Delta_P$, and repeated
  univariate Euclidean division yields polynomials $Q_0, \dots, Q_{d_0} \in \F[y, z]$ of total
  degree $\le \Delta_P$ with $P_f(y, z) = Z_{H_y}(y) Q_0(y, z) + \sum_{j=1}^{d_0} Z_{H_0}(z_j)
  Q_j(y, z)$ identically in $\F[y, z]$. The bundled polynomial
  \[
    G(u, y, z) \;:=\; L_{\eta_*}(u) f(y, z) + \sum_{j=0}^{d_0} L_{\eta_j}(u) Q_j(y, z)
  \]
  has total degree $\le \Delta_G$ in all $d_0 + 2$ variables simultaneously, satisfies $G(\eta_*, y, z) = f(y, z)$ and $G(\eta_j, y, z) = Q_j(y, z)$, and its full evaluation table over $\F^{d_0+2}$ is deterministically computable in time $2^{O(h)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), set $X(y, z) := 1$ if $f(y, z) = 1$ and $0$ otherwise. At every clause $(\gamma, \alpha)$,
$P_f(\gamma, \alpha) = 0$ forces some $i \in \{1, 2, 3\}$ with $f(B_i(\gamma), \alpha + U_i(\gamma))
= \bar{c}_i(\gamma) \in \{0, 1\}$, which forces $X(B_i(\gamma), \alpha + U_i(\gamma)) =
\bar{c}_i(\gamma)$ and satisfies literal $i$, so $x \in H$.

For (2), each satisfied clause has a zero factor, so $P_f$ vanishes at every grid
point. Substituting degree-$< |H_0|$ polynomials into each monomial of $f$ multiplies total degree
by at most $|H_0| - 1$, giving $\deg_{\mathrm{tot}}(P_f) \le 3(|H_0|-1)\Delta_f = \Delta_P$.
Dividing $P_f$ sequentially by monic univariate divisors $Z_{H_y}(y), Z_{H_0}(z_1), \dots,
Z_{H_0}(z_{d_0})$ never increases total degree and leaves a remainder with individual degrees $<
|H_0|$ vanishing on $H_y \times H_0^{d_0}$, hence identically $0$. Multiplying by degree-$(d_0+1)$
Lagrange factors $L_\eta(u)$ yields $\deg_{\mathrm{tot}}(G) \le \Delta_P + d_0 + 1 = \Delta_G$.
For the time bound, use tensor-product interpolation of the grid assignment.
Compute $P_f$ by expanding each monomial after substitution and taking the
three-factor product. The substitution factors and their partial products,
the divisions and the final bundling all have degree at most $\Delta_G$.
Each dense coefficient array has at most $(\Delta_G+1)^a<q_0^a=2^F$ entries.
The number of monomials to expand, the work per expansion, and long division
by the fixed univariate polynomials are each polynomial in $2^F$ and $h$.
Evaluating at all $2^F$ points still takes $2^{O(h)}$ time.
\end{proof}

Use $\Enc_{\F}=\Just_b$ for one field element and $\Enc=\Just_{2F}$ for the
outer seed. Write $\ell_{\rm cw}=O(b)$ and $L_{\rm hdr}=O(h)$ for the respective
lengths. Throughout let $\delta_{\rm cw}=\delta_{\rm hdr}=1/40$ denote certified
distance lower bounds. An outer oracle is a table
$\Pi_{\rm out}\colon\F^a\times[\ell_{\rm cw}]\to\{0,1\}$.
Draw an outer seed $r_0=(u_0,y_0,z_0,w)$ uniformly from $\F^{2a}$, with
$w=(w_u,w_y,w_z)$ and $z_0,w_z\in\F^{d_0}$. Write $\mathrm{Obj}_k$ for the following arrays, indexed by $k=0,\ldots,4$.
\begin{itemize}
  \item Array zero for the low-degree test uses $\ell_0(t)=(u_0,y_0,z_0)+tw$ for $t\in\F$.
  \item For $1\le i\le3$, the clause test uses
  $\ell_i(t)=(\eta_*,B_i(y_0),z_0+U_i(y_0))+tw$ for $t\in\F\setminus\{0\}$.
  \item Array four for the quotient test uses $\Pi(s,t)=(s,y_0,z_0)+tw$
  for $(s,t)\in\F\times(\F\setminus\{0\})$.
\end{itemize}
Distances on each array count parameter values with multiplicity, even for zero
directions or a plane of rank below two. For any fixed parameter value the point
has a uniform marginal on $\F^a$. For $\ell_0$ this follows from the uniform
base point. For the other arrays, $tw$ is uniform conditional on the base since
$t\ne0$. The punctures remove exactly the parameters where this argument could fail.

Build a virtual input $W_{r_0}=(W_{\rm hdr},W^{(0)},\ldots,W^{(4)})$ by
concatenation in a fixed order. For each array concatenate the $\ell_{\rm cw}$-bit
rows at its points. Repeat array zero $q_0-1$ times, each clause array $q_0$
times, and the plane once. This gives five pieces of equal length, in total
$L_w=5q_0(q_0-1)\ell_{\rm cw}$. Prepend $M_{\rm hdr}=\lceil L_w/L_{\rm hdr}\rceil$
copies of $\Enc(r_0)$. The new length $L_W=L_w+M_{\rm hdr}L_{\rm hdr}$
is between $2L_w$ and $3L_w$ since $L_{\rm hdr}\le L_w$ for large $h$.
The header has weight at least $1/2$ and each other piece has weight at least $1/15$.

Let $D_{\rm out}(x)$ be a circuit with input $W$ of this length. The description
depends on $x$ and $h$ alone. It learns $r_0$ only from its input. It accepts
precisely when all of the following conditions hold.
\begin{enumerate}
  \item All $M_{\mathrm{hdr}}$ blocks of $W_{\mathrm{hdr}}$ are identical and equal to $\Enc(r_0)$ for a decoded $r_0 = (u_0, y_0, z_0, w)$.
  \item All $q_0 - 1$ blocks of $W^{(0)}$ are identical, consist of valid $\Enc_{\F}$ codewords, and
  decode to a univariate polynomial $g_0 \in \F[t]_{\le \Delta_G}$ on $\F$.
  \item For $i \in \{1, 2, 3\}$, all $q_0$ blocks of $W^{(i)}$ are identical, consist of valid
  $\Enc_{\F}$ codewords, and decode to $g_i \in \F[t]_{\le \Delta_G}$ on $\F \setminus \{0\}$.
  \item Decode $W^{(4)}$ as valid codewords for $v_4(s,t)$.
  On fixed $S_0\subset\F$ and $T_0\subset\F\setminus\{0\}$ of size $\Delta_G+1$
  interpolate $g_4(s,t)=\sum_{i,j=0}^{\Delta_G}c_{i,j}s^it^j$ from $S_0\times T_0$.
  Require $c_{i,j}=0$ for $i+j>\Delta_G$ and $g_4=v_4$ on the entire punctured grid.
  \item The extrapolated values $g_i(0)$ and $g_4(\eta_j,0)$ satisfy
  \[
    \prod_{i=1}^{3} \bigl(g_i(0) + \bar{c}_i(y_0)\bigr) = Z_{H_y}(y_0)\, g_4(\eta_0, 0) + \sum_{j=1}^{d_0} Z_{H_0}(z_{0, j})\, g_4(\eta_j, 0).
  \]
\end{enumerate}

\paragraph{Size of the outer decision circuit.}
Compare copies bit by bit and use the matrices of Lemma~\ref{lem:justesen}
to test and invert valid codewords. For the plane, multiply its selected submatrix
on the two sides by the inverse evaluation matrices for $S_0$ and $T_0$,
respectively, with the second matrix transposed. Test the coefficients above
total degree $\Delta_G$ for zero. Re-evaluate in the two coordinates successively
and compare with the full array. Each pass uses $O(q_0^3)$ field operations,
since the matrices have dimensions at most $q_0$. The univariate checks use
the same method in one coordinate. The interpolation sets exist by
\eqref{eq:outer-thresholds}. Code checks cost $O(q_0^2 b^2+L_{\rm hdr}^2)$ gates,
and the vanishing polynomials, interpolated signs and tag evaluations in the last
test take $O(q_0^2)$ field operations. Schoolbook field operations cost $O(b^2)$
gates. Hence we obtain $O(q_0^3b^2)$ gates constructible in deterministic
$\operatorname{poly}(h)$ time.

\begin{theorem}[Robust soundness of the outer verifier]
\label{thm:outer-robust}
Set
$\rho_0 := \min(\delta_{\mathrm{hdr}}/4,\, \delta_{\mathrm{cw}}/15000) = 1/600000$ and
$\varepsilon_{\mathrm{rob}} := 1/500$. If $x \in H$, then the honest oracle $\Pi_{\mathrm{out}}(p,
\cdot) = \Enc_{\F}(G(p))$ satisfies $D_{\mathrm{out}}(x; W_{r_0}) = 1$ for every $r_0$. If $x \notin
H$, then for every binary oracle $\Pi_{\mathrm{out}}$,
\[
  \PrOp_{r_0 \sim \F^{2(d_0+2)}}\!\Bigl[\Delta_{\mathrm{bit}}\bigl(W_{r_0},\, D_{\mathrm{out}}(x)^{-1}(1)\bigr) \ge \rho_0\Bigr] \ge \varepsilon_{\mathrm{rob}} = \frac{1}{500}.
\]
\end{theorem}

\begin{proof}
The honest restrictions have the required total degrees even on degenerate
arrays. At $t=0$ they give the three assignment values and all the quotient
values in Lemma~\ref{lem:arith}(2), so the final check holds.

Now assume $x\notin H$. For an arbitrary outer oracle choose once and for all,
with fixed tie breaking, the nearest-codeword decoding $T(p)$ of every row at $p$.
For any $g\ne T(p)$ minimality and the triangle inequality give
\begin{equation}
  \Delta_{\mathrm{bit}}\bigl(\Pi_{\mathrm{out}}(p, \cdot), \Enc_{\F}(g)\bigr) \ge \frac{1}{2} \Delta_{\mathrm{bit}}\bigl(\Enc_{\F}(T(p)), \Enc_{\F}(g)\bigr) \ge \frac{\delta_{\mathrm{cw}}}{2}.
\label{eq:cw-tri}
\end{equation}
Let $\mathcal{E}_{\mathrm{close}}$ be the event that some $W^* \in D_{\mathrm{out}}(x)^{-1}(1)$
satisfies $\Delta_{\mathrm{bit}}(W_{r_0}, W^*) < \rho_0$, and suppose for contradiction
$\PrOp[\mathcal{E}_{\mathrm{close}}] > 0.998$. Choose one such $W^*$ on this event.

\emph{Header binding.} If $W^*_{\mathrm{hdr}}$ encoded $r^*_0 \neq r_0$, then every block would
differ from $\Enc(r_0)$ on $\ge \delta_{\mathrm{hdr}}$, forcing $\Delta_{\mathrm{bit}}(W_{r_0}, W^*)
\ge \delta_{\mathrm{hdr}} / 2 > \rho_0$, impossible. Hence $r^*_0 = r_0$.

\emph{Symbol distance.} Since each $W^{(k)}$ has weight $\ge 1/15$ inside $W_{r_0}$,
$\mathcal{E}_{\mathrm{close}}$ implies $\Delta_{\mathrm{bit}}(W^{(k)}, W^{*(k)}) < 15 \rho_0$.
Letting $g^*_k$ be the degree-$\le \Delta_G$ polynomial encoded in $W^{*(k)}$,
averaging~\eqref{eq:cw-tri} yields $\Delta_{\mathrm{sym}}(T|_{\mathrm{Obj}_k}, g^*_k) < 30 \rho_0 /
\delta_{\mathrm{cw}} \le 0.002$ for all $k \in \{0, \dots, 4\}$.

\emph{Line-point test.} For each affine line $\ell \subset \F^{d_0+2}$, let $P_\ell \in \F[t]_{\le
\Delta_G}$ minimize $\Delta_{\mathrm{sym}}(T|_\ell, P_\ell)$. The minimum is invariant under affine
changes of line parameter.
For a close view with $w\ne0$ it is below $0.002$ by the polynomial on array zero.
On all other views use the trivial bound one. Conditioning on $w \neq 0$ (probability $\ge 1 -
10^{-4}$ by~\eqref{eq:outer-thresholds}) induces the exact uniform distribution on affine lines and
points on them, so
\[
  \PrOp_{\ell, a \in \ell}[T(a) \neq P_\ell(a)] \le \frac{0.002 + 0.002}{1 - 10^{-4}} < 0.0041 < 0.01.
\]
By~\citet[Theorem~1.2]{HKSS2023} and $q_0 > C_{\mathrm{FS}} \Delta_G$, there exists a global
polynomial $G : \F^{d_0+2} \to \F$ of total degree $\le \Delta_G$ with $\delta_G :=
\Delta_{\mathrm{sym}}(T, G) \le 4 \cdot 0.0041 = 0.0164$.

\emph{Simultaneous recovery.} Because every point in arrays $k \in \{1, 2, 3, 4\}$ is uniform in
$\F^{d_0+2}$, $\Eop_{r_0}[\Delta_{\mathrm{sym}}(T|_{\mathrm{Obj}_k}, G|_{\mathrm{Obj}_k})] =
\delta_G \le 0.0164$.
This expectation is over the original seed, without conditioning on closeness. By Markov's
inequality and a union bound over the $4$ objects, the event $\mathcal{E}_{\mathrm{good}} :=
\{\forall k \in \{1,2,3,4\},\, \Delta_{\mathrm{sym}}(T|_{\mathrm{Obj}_k}, G|_{\mathrm{Obj}_k}) <
0.2\}$ satisfies $\PrOp[\mathcal{E}_{\mathrm{good}}] \ge 1 - 4(0.0164/0.2) = 0.672$. On
$\mathcal{E}_{\mathrm{close}} \cap \mathcal{E}_{\mathrm{good}}$, $\Delta_{\mathrm{sym}}(g^*_k,
G|_{\mathrm{Obj}_k}) < 0.202$ for $k \in \{1, 2, 3, 4\}$. Yet distinct degree-$\le \Delta_G$
univariate polynomials on $\F \setminus \{0\}$---and distinct total-degree-$\le \Delta_G$ bivariate
polynomials on $\F \times (\F \setminus \{0\})$ by Schwartz--Zippel---differ on $\ge 1 -
\frac{\Delta_G}{q_0 - 1} > 0.99 > 0.202$. This comparison is on the parameter domains, so it also
holds in the degenerate cases.
Hence $g^*_k \equiv G|_{\mathrm{Obj}_k}$ for $k = 1, 2, 3, 4$. Evaluating at $t = 0$ gives $g^*_i(0)
= \tilde{f}(B_i(y_0), z_0 + U_i(y_0))$ and $g^*_4(\eta_j, 0) = \tilde{Q}_j(y_0, z_0)$, where
$\tilde{f}(y, z) := G(\eta_*, y, z)$ and $\tilde{Q}_j(y, z) := G(\eta_j, y, z)$ have total degree
$\le \Delta_G$.

\emph{Discrepancy.} Define the discrepancy polynomial
\[
  E(y, z) \;:=\; P_{\tilde{f}}(y, z) - Z_{H_y}(y)\tilde{Q}_0(y, z) - \sum_{j=1}^{d_0} Z_{H_0}(z_j)\tilde{Q}_j(y, z).
\]
On $\mathcal E_{\rm close}\cap\mathcal E_{\rm good}$, whose probability is
at least $1-0.002-0.328=0.670$, the last check implies $E(y_0,z_0)=0$.
But $E$ is a fixed polynomial. If it vanished identically, restriction to the grid
would give $P_{\tilde f}=0$ there and Lemma~\ref{lem:arith}(1) would give $x\in H$.
Moreover its total degree is at most
$\max(3(|H_0|-1)\Delta_G,|H_0|+\Delta_G)=\Delta_E$.
The marginal of $(y_0,z_0)$ is uniform. Schwartz--Zippel therefore bounds the
probability of a zero by $\Delta_E/q_0<0.01$, a contradiction.
\end{proof}

\subsection{Composition and balancing the proof queries}
\label{subsec:compose}

\paragraph{A fixed list of queries for each inner seed.}
Apply the PCPP of \citet[Definition~1.9 and Theorem~1.12]{Paradise2020} to
the explicit circuit $D_{\rm out}(x)$ and the implicit string $W_{r_0}$.
The explicit description contains no $r_0$. The rejection guarantee at distance
at least $\rho_0$ is at least $\alpha\rho_0$ for every auxiliary proof, including
when the circuit has no satisfying input. For sampling a finite product space
of size $n$ use $\lceil\log n\rceil$ bits, accepting immediately for indices outside
$[n]$ \citep[Appendix~B.1]{Paradise2020}. This preserves perfect completeness
and loses at most a factor two in rejection. Use a fixed number $l$ of independent
trials on the same proof and accept only if all pass. Choose $l$ so that
$(1-\alpha\rho_0/2)^l\le 1/2$. Write $\varepsilon_{\rm in}=1/2$ for the guaranteed
rejection bound.

For fixed coins expand the constant-depth binary answer tree of the verifier,
issuing the union of the queries on all paths. There are constantly many.
The decision follows the path selected by the answers. Thus we can compute the
query lists and the truth table of a predicate $\Phi_{x,r_{\rm in}}$ from $x$
and the inner coins $r_{\rm in}$ in $\operatorname{poly}(h)$ time.
By appending ignored queries to valid locations, arrange exactly $q_W$ virtual
input queries and $q_\pi$ auxiliary proof queries for positive constants
$q_W,q_\pi$. A dummy auxiliary position can be added if necessary.
These constants include all repetition and conversion costs.

Pad explicit descriptions to a common length at each $h$ and allow unused
proof positions and ignored coins up to common polynomial length and
logarithmic randomness bounds. Take the inner proof length to be $P_{\rm in}$
and the number of coin strings to be $J=2^{R_{\rm in}}$, where
$R_{\rm in}=O(\log h)$ and $J\ge L_W>\ell_{\rm cw}$.
These choices are computable from $h$ alone. Each accepting pair
$(D_{\rm out}(x),W_{r_0})$ has a deterministically computable canonical inner
proof $\pi^{(r_0)}$ in time $\operatorname{poly}(h)$. We use a distinct proof
for each of the $2^{2F}$ possible $r_0$.

\paragraph{Copy counts.}
A query occurrence is a pair consisting of $r_{\rm in}$ and a slot in one
of its two lists. List all occurrences in a fixed order. The list is independent
of the outer seed, so the uniform point marginals proved above apply separately
to every occurrence that reads a table row. An occurrence reading a header bit
will be answered by computation alone.

For $k\ge1$ set $m(k)=\max(2,\lceil\sqrt{k}\rceil)$ and $M(k)=m(k)^2$.
Then $k\le M(k)\le4k$ and $M(k)\ge4$. On the $M(k)$ copies use the graph
of Section~\ref{sec:hypotheses} with vertex set $V_k=[M(k)]\cong\Z_{m(k)}^2$.
If a binary labeling $f$ has minority fraction $\theta\le1/2$, the probability
of disagreement on a uniform starting vertex and port satisfies
\begin{equation}
\label{eq:cheeger}
 \PrOp[f(u)\ne f(\mathrm{nbr}(u,p))]
 \ \ge\ 2(1-\lambda_2)\theta(1-\theta)
 \ \ge\ \gamma_{\rm gap}\theta,\qquad \gamma_{\rm gap}=1/10 .
\end{equation}
Indeed this probability is $2\langle f,(I-P)f\rangle$ in the uniform inner
product for normalized adjacency $P$. Subtract the mean and use the eigenvalue
bound on the orthogonal complement of the constants.

\emph{Outer table.}
Let $c(e)$ be the number of occurrences that read bit $e\in[\ell_{\rm cw}]$
of a row of any of the five arrays, counting all repetitions. Write
\[
 C_{\rm tot}=\sum_e c(e)\le q_W J,\qquad
 B_*=\max(1,\lceil C_{\rm tot}/\ell_{\rm cw}\rceil),\qquad
 k_e=\max(1,\lceil c(e)/B_*\rceil).
\]
Since $k_e\le c(e)/B_*+1$, we have $\sum_e k_e\le 2\ell_{\rm cw}$,
even if some or all counts vanish. Replace bit $e$ of \emph{every} row by
$M_e=M(k_e)$ copies. Distribute its $c(e)$ occurrences cyclically over
the first $k_e$ copies. Each copy receives at most
$\lceil c(e)/k_e\rceil\le B_*$ occurrences. The active and padded row lengths obey
\[
 4\ell_{\rm cw}\ \le\ L_o:=\sum_e M_e\ \le\ 8\ell_{\rm cw}
 \ \le\ \bar L_o:=2^{\lceil\log(8\ell_{\rm cw})\rceil}<16\ell_{\rm cw}.
\]

\emph{Inner table.}
Let $d_j$ count the occurrences reading proof position $j\in[P_{\rm in}]$.
Omit the positions with $d_j=0$. At each seed $r_0$, replace each remaining
position by $M_j=M(d_j)$ copies. Assign the $d_j$ occurrences to distinct
copies in $[d_j]$. Since $\sum_jd_j=q_\pi J$, the row lengths obey
\[
 q_\pi J\ \le\ L_i:=\sum_{j:d_j>0} M_j\ \le\ 4q_\pi J
 \ \le\ \bar L_i:=2^{\lceil\log(4q_\pi J)\rceil}<8q_\pi J.
\]
In either table, $\slot(e,u)$ or $\slot(j,u)$ denotes the row offset of copy $u$
in consecutive clusters ordered by bit index. All offsets and occurrence
assignments are computed by enumerating polynomially many inner coins.
The actual lengths $L_o,L_i$ may depend on $x$. Their padded lengths do not.

\paragraph{Addresses and randomness.}
In the outer table use $m_o=F+\log\bar L_o=4h+O(\log h)$ address bits.
The inner table needs $m_i'=2F+\log\bar L_i=8h+O(\log h)$ bits.
Increase $h_0$ so both fit in $m-1=9h-1$ bits. Put
$\Delta_o=m-1-m_o$ and $\Delta_i=m-1-m_i'$.
Use a leading bit zero for the outer table and one for the inner table.
Following the leading bit, use $\Delta_o$ or $\Delta_i$ bits to select a
replica of that entire table. The canonical prover fills all copies and replicas
identically and all unused slots with zeros. The honest table evaluations, the
$2^{2F}$ polynomial-time inner proofs and the final $2^{9h}$ bits of output
together cost $2^{O(h)}$ deterministic time, including any polynomial overhead
for accessing the tables on tapes.

Use independent uniform random bits
\[
 r=(u_0,\tilde y,z_0,w,\tau_o,\tau_i)\in
 \F^{2a}\times\{0,1\}^{\Delta_o}\times\{0,1\}^{\Delta_i}.
\]
Their length is
$R=2F+\Delta_o+\Delta_i=18h-2-F-\log\bar L_o-\log\bar L_i
=14h+O(\log h)$.
Choose the following three tests with probabilities $1/2,1/4,1/4$ and use a
uniform index within the chosen branch set.
\begin{enumerate}
 \item \emph{Simulation.} Use $\Sigma_1=\F\times\{0,1\}^{R_{\rm in}}$.
 For $\sigma=(y_0,r_{\rm in})$ set $r_0=(u_0,y_0,z_0,w)$, ignoring $\tilde y$.
 Compute requested header bits from $\Enc(r_0)$ using their indices modulo
 $L_{\rm hdr}$. For an occurrence assigned copy $u$ of bit $e$ at point $p$,
 query $(0,\tau_o,p,\slot(e,u))$. For an auxiliary occurrence assigned copy
 $u$ of $j$, query $(1,\tau_i,r_0,\slot(j,u))$. Apply $\Phi_{x,r_{\rm in}}$
 to the resulting answers in list order.
 \item \emph{Outer consistency.}
 Use $\Sigma_2=\{(e,u,p):e\in[\ell_{\rm cw}],\,u\in V_{k_e},\,p\in[8]\}$.
 In replica $\tau_o$ at row $(u_0,\tilde y,z_0)$, compare copy $u$ of bit $e$
 to its port-$p$ neighbor. Accept on equality.
 \item \emph{Inner consistency.}
 Use $\Sigma_3=\{(j,u,p):d_j>0,\,u\in V_{d_j},\,p\in[8]\}$.
 In replica $\tau_i$ at row $(u_0,\tilde y,z_0,w)$, make the same comparison
 in the cluster of $j$.
\end{enumerate}
The disjoint union $\Sigma=\Sigma_1\sqcup\Sigma_2\sqcup\Sigma_3$ has
component sizes $q_0J$, $8L_o$ and $8L_i$, respectively. These are polynomial in $h$.
There are at most $q=q_W+q_\pi$ queries even for a consistency test since $q\ge2$.

\begin{proposition}[Smoothness and soundness]
\label{prop:smooth-sound}
The resulting verifier has perfect completeness, aggregate smoothness with
$\kappa=16q+24$, and soundness at most $s=1-\varepsilon_{\rm tot}$, where
\[
 B_{\max}=\max\{8(q_W+1),4q_\pi\},\qquad
 \varepsilon_{\rm tot}
 =\frac{\gamma_{\rm gap}\varepsilon_{\rm rob}\varepsilon_{\rm in}}{4 B_{\max}}
 =\frac{1}{40000 B_{\max}}.
\]
\end{proposition}

\begin{proof}
Identical honest copies pass consistency, and the canonical proofs pass the simulation.
For smoothness count expected hits on a fixed active address, conditional on each
test separately. Unused padding has zero hits. In the simulation, averaging over
$y_0$ in the branch and the remaining seed in $r$ gives a uniform $r_0$ independent
of $r_{\rm in}$. An outer copy has at most $B_*$ occurrences, each with uniform
point marginal. An inner copy has at most one, with uniform seed. The two bounds
on expected hits are therefore
\begin{align*}
 \text{outer}\quad &\frac{B_*}{J}2^{-\Delta_o-F}
   =\frac{B_*\bar L_o}{J}\,2^{-(m-1)}
   \le 32(q_W+1)2^{-m},\\
 \text{inner}\quad &\frac{1}{J}2^{-\Delta_i-2F}
   =\frac{\bar L_i}{J}\,2^{-(m-1)}
   <16 q_\pi 2^{-m}.
\end{align*}
Here $B_*\le q_W J/\ell_{\rm cw}+1$ and $J\ge\ell_{\rm cw}$.
In the corresponding consistency test each endpoint is uniform among the active
copies of a uniform row and replica, since every port is a permutation.
Together the endpoints contribute $2(\bar L_o/L_o)2^{-(m-1)}\le16\cdot2^{-m}$
or $2(\bar L_i/L_i)2^{-(m-1)}\le32\cdot2^{-m}$.
Weighting the three tests bounds the respective totals in units of $2^{-m}$
by $16q_W+20$ and $8q_\pi+8$, both at most $\kappa$.

For soundness fix $x\notin H$, an arbitrary proof and any pair $(\tau_o,\tau_i)$.
Decode by majority within each cluster of each row, breaking ties toward zero
and filling omitted inner bits with zeros. Let $\beta$ be the number of outer
copies disagreeing with their cluster majority divided by $2^F L_o$, and
$\theta$ the corresponding inner fraction with denominator $2^{2F}L_i$.
These averages weight a cluster by its size. By \eqref{eq:cheeger}, the
consistency tests reject with probabilities at least
$\gamma_{\rm gap}\beta$ and $\gamma_{\rm gap}\theta$.

The decoded outer table defines a single oracle independent of $r_0$.
By Theorem~\ref{thm:outer-robust} and the PCPP guarantee for every auxiliary proof
at each far seed, simulation on the decoded tables rejects with probability at least
$A=\varepsilon_{\rm rob}\varepsilon_{\rm in}=1/1000$.
The actual simulation differs from it only if a minority copy is read.
Summing the occurrence bounds above with the replicas now fixed bounds this probability by
\[
 (2^F L_o\beta)\frac{B_*}{J2^F}
 +(2^{2F}L_i\theta)\frac{1}{J2^{2F}}
 \le 8(q_W+1)\beta+4q_\pi\theta\le B_{\max}X,\qquad X=\beta+\theta.
\]
Thus conditional rejection is at least
\[
 \tfrac12\max(0,A-B_{\max}X)+\tfrac{\gamma_{\rm gap}}4 X
 \ \ge\ \frac{\gamma_{\rm gap} A}{4B_{\max}}.
\]
The expression decreases up to $X=A/B_{\max}$ and increases thereafter.
Averaging over replicas proves the claim. No relation between different replicas
of a dishonest proof is required.
\end{proof}
\subsection{Binary circuits for a fixed branch}
\label{subsec:f16}

A consistency test uses wires and one equality gate. In a simulation branch
$\sigma=(y_0,r_{\rm in})$, all query slots and the entire decision truth table
are fixed. The table has $q_W+q_\pi$ inputs and hence constant circuit size.
An inner address is wiring alone. Since the header code is linear, each header
bit costs $O(F)$ binary XOR gates, with a possible constant flip.
For any outer query, the array and its parameters are fixed. Its point has form
\[
  v_\sigma+v(u_0,z_0)+t w\in\F^a ,
\]
where $t$ and $v_\sigma$ are constants for this query and $v$ selects coordinates
or zero. In particular $B_i(y_0)$ and $U_i(y_0)$ are precomputed.
This is why $y_0$ belongs to the branch. The remaining products are all by constants.

\begin{lemma}[Eight-way multiplication and Barrett reduction]
\label{lem:f16}
For a monic $g\in\F_2[X]$ of degree $b\ge2$ and a fixed $t\in\F_2[X]$ of
degree below $b$, the map $A\mapsto At\bmod g$ on inputs of degree below $b$
has explicit binary circuits of size $O(b^{\log_8 15})$.
\end{lemma}

\begin{proof}
Embed the coefficients in $\F_{16}=\F_2[\omega]/(\omega^4+\omega+1)$.
Let $M(k)$ bound the cost of multiplying a polynomial of length $8^k$ over this
field by a fixed one of the same length. We may take $M(0)=34$, since
schoolbook multiplication needs 16 bit products, nine additions on the diagonals
and at most six more for reduction.

To handle length $8^{k+1}$, set $n=8^k$ and split both factors into eight
length-$n$ blocks, regarding them as polynomials of degree at most seven in
$Y=X^n$. Evaluate at 15 distinct field elements, perform 15 recursive products,
and interpolate in $Y$ by the inverse Vandermonde matrix. This works over the
coefficient ring $\F_{16}[X]$ because the evaluation matrix already has an
inverse over the field. Evaluation of the fixed operand is free. Each output
bit of a linear combination of eight field elements uses at most 31 XORs.
Evaluation thus costs at most $15\cdot4\cdot31n=1860n$ gates. Each of the
$2n-1$ product positions requires 15 combinations of 15 field elements,
costing at most $2n\cdot15\cdot4\cdot59=7080n$ gates.
Restoring $Y=X^n$ adds at most $14\cdot4n=56n$ gates for overlapping blocks.
Consequently, with $C_{\rm lin}=8996$,
\[
 M(k+1)\le15M(k)+C_{\rm lin}8^k,\qquad
 7M(k)+C_{\rm lin}8^k\le(7M(0)+C_{\rm lin})15^k.
\]
The second inequality follows by induction. Padding to
$8^{\lceil\log_8 b\rceil}<8b$ gives the exact unreduced product $C=At$ in
$O(b^{\log_8 15})$ gates. Its coefficients lie in the embedded prime field.

Write $C=Qg+R'$, $\deg Q\le b-2$, $\deg R'<b$, and $g=X^b+g_{\rm lo}$.
Set $\rev_j(P)=X^jP(1/X)$. Reversal costs no gates and gives
\[
 \rev_{2b-2}(C)\equiv \rev_{b-2}(Q)\rev_b(g)\pmod{X^{b-1}}.
\]
The constant term of $\rev_b(g)$ is one. Precompute its inverse modulo $X^{b-1}$,
multiply by the truncated reversal of $C$ and truncate again to recover
$\rev_{b-2}(Q)$. Then $R'=(C+Qg_{\rm lo})\bmod X^b$.
Including $At$, this uses three products of length at most $b$ with fixed
operands and at most $b$ final XORs.
\end{proof}

There are at most $q_W$ such addresses and $a=O(h/\log h)$ coordinates of
$b=O(\log h)$ bits per address. The total cost, including the header and
decision, is $O(h+ab^{\log_8 15})=O(h(\log h)^{\log_8 15-1})$.
Since $15^{1000}<8^{1303}$, this is $o(h\sqrt{\log h}/\log\log h)$.
The recursive circuits and all branch-dependent constants are constructed in
$\operatorname{poly}(h)$ time. This proves Theorem~\ref{thm:pcp}. \qed
\section{From counting to constant prediction error}
\label{sec:stage1}

\begin{theorem}[Constant error at all large lengths]
\label{thm:stage1}
Assume $\mathsf H_{\rm sp}(C_0,D)$. There exist $f\in\E^{\NP}$ and $a_1>0$
such that for all sufficiently large $m$ every $B_2$-circuit of size at most
$a_1m\sqrt{\log m}$ has error at least $\epsilon_0=(1-s)/(2\kappa)$ against
$f_m$ under $U_m$.
\end{theorem}

\subsection{The constructive hierarchy}

For every input length $d$ put
\[
 h(d)=\lfloor d^{1/4}\rfloor,\qquad T_{\rm hier}(d)=2^{\lfloor3h(d)/4\rfloor}.
\]
We use \citet[Theorem~3.3.1]{Ren2025}, following
\citet{FortnowSanthanam2014} and \citet{CLW2020}. For a sufficiently large
universal $c_{\rm hier}$ its time bound $T$ must satisfy
$d(\log d)^{c_{\rm hier}+1}\le T(d)\le 2^{\operatorname{poly}(d)}$ and be
computable in binary from binary $d$ in time polynomial in $\log d$ and $\log T(d)$.
The inequalities hold eventually here. One can take an integer fourth root
and write one followed by $\lfloor3h(d)/4\rfloor$ zeros in that time.
Enlarge finitely many small values of $T_{\rm hier}$ if needed.

The theorem gives a language $H\in\NTIME(T_{\rm hier}(d))$
on a multitape machine
and a deterministic refuter $\mathcal R$ with an $\NP$ oracle. For every fixed
nondeterministic random-access machine $M$ using at most $\lfloor d/10\rfloor$
guess bits and time at most
$T_{\rm hier}(d)/(\log T_{\rm hier}(d))^{c_{\rm hier}}$,
the refuter, given $1^d$ and $M$, finds an $x$ of length $d$ with
$M(x)\ne H(x)$ for every sufficiently large $d$. Here $M$ ignores advice
and the refuter supplies the all-zero advice string in the theorem.
Its time is polynomial in $T_{\rm hier}(d)$ with adaptive oracle queries.
A multitape competitor can keep head indices on address tapes with
polylogarithmic overhead and no additional guesses. The time slack below absorbs it.

\paragraph{Why the refuter can find a discrepancy.}
We recall the argument of \citet[Section~3.3.1]{Ren2025} to specify the role of
the oracle. In the hierarchy construction, fix the machine description, advice
and remaining padding of the hard input, and let $x_i$ range over the strings
obtained by varying the $g=\lfloor d/10\rfloor$ witness bits in binary order.
Let $A_i$ indicate that $M$ accepts $x_0$ on the particular guess string $i$,
padding unused guesses. The clocked simulation first tests $A_i$ deterministically.
If $A_i=1$, then $H(x_i)=0$. Otherwise $H(x_i)=M(x_{i+1})$ except at
$i=2^g-1$, where the value is one. The cited theorem supplies the multitape
simulation within $T_{\rm hier}$.

If $M(x_0)=1$, find the least accepting $j$ by prefix queries. Then
$M(x_0)=1$ and $H(x_j)=0$. If $M(x_0)=0$, take $j=2^g-1$ and the endpoints
are zero and one. In either case $H(x_i)=M(x_{i+1})$ for $i<j$. Bisect
\[
  M(x_0),M(x_1),\ldots,M(x_j),H(x_j)
\]
retaining unequal endpoints, until adjacent entries differ. The left entry
identifies an input where $M$ errs, even if the list is nonmonotone or $j=0$.
Each query about a machine computation can include the time bound in unary,
so an $\NP$ predicate suffices. There are $O(d)$ queries of length polynomial
in $T_{\rm hier}(d)$. This explains why the extraction time is
$2^{O(h)}$ with an $\NP$ oracle at $d=h^4$.

\subsection{A one-sided machine for proof tables}

Fix $H$ first and apply Theorem~\ref{thm:pcp} at $d=h^4$.
Set $K=9$, choose a positive integer $\widehat C_0\ge C_0$, and define
\[
 L(m)=\left\lfloor\sqrt{\lfloor\log m\rfloor}\right\rfloor,\qquad
 s_1(m)=\left\lfloor\frac{m L(m)}{2\widehat C_0 q K}\right\rfloor .
\]
The competitor $M$ rejects after a polynomial-time length check unless
$d=h^4$ with $h\ge h_0$. On the remaining inputs $x$ it
guesses a description of a $B_2$-circuit $C$ on $m=Kh$ inputs of size at most
$s_1(m)$. It rejects malformed descriptions. Encode a topological gate list,
each gate by a four-bit truth table and two indices, followed by the output
index. A fixed padded description uses $O(h(\log h)^{3/2})$ bits, hence at most
$\lfloor d/10\rfloor$ for large $h$. Increase the fixed cutoff $h_0$ so that
the guess cap holds on every length.

For each $\sigma$ construct the composed verifier on $r$ by evaluating
the address outputs, using $q_\sigma$ copies of $C$, and feeding their answers
into the decision circuit. This composition is acyclic by nonadaptivity.
Its actual gate count $g_\sigma$ is at most $q s_1(m)+|A_{x,\sigma}|$.
Let $N_\sigma$ count the seeds $r$ on which it accepts. A parsimonious
Tseitin encoding has $v_\sigma=R+g_\sigma$ variables. For each gate exclude the
four inconsistent input-output triples by clauses and require the output wire
to be true. Simplify constants, keeping the declared variables. Constant
outputs can also be counted directly. Every accepting seed has a unique
extension and every rejecting seed has none. The density is bounded by
\[
  \frac{4g_\sigma+1}{R+g_\sigma}<4+\frac1R\le5\le D .
\]
In particular, a smaller actual gate count causes no density problem.
Uniformly in $\sigma$,
\[
 R\le v_\sigma\le R+q s_1(Kh)+|A_{x,\sigma}|
 =\left(\frac1{2\widehat C_0}+o(1)\right)h\sqrt{\log h}.
\]
Since $R=\Theta(h)$, $\log v_\sigma=\log h+O(\log\log h)$.
Thus $C_0v_\sigma/\sqrt{\log v_\sigma}\le(1/2+o(1))h$.
The sparse counting hypothesis gives the required exact $N_\sigma$ within
this exponent up to a polynomial factor.

The machine accepts its guess precisely when
\begin{equation}
 \label{eq:accept}
 p(C)=\sum_{\sigma\in\Sigma}w_\sigma N_\sigma/2^R>(1+s)/2 .
\end{equation}
Multiplication by $4|\Sigma_1||\Sigma_2||\Sigma_3|\,2^R\operatorname{den}(s)$
clears both sides. The integers in this comparison have $O(h)$ bits. There are polynomially many
branches, so the total time per nondeterministic path is bounded by
$2^{(1/2+o(1))h}$. This is $o(T_{\rm hier}(h^4)/(\log T_{\rm hier}(h^4))^{c_{\rm hier}})$
since the difference in exponents is $(1/4-o(1))h$. The alternative length
check takes polynomial time on all other lengths, also within the hierarchy
bound eventually. The machine uses only fixed integer constants
and computable length-dependent cutoffs. We use the usual asymptotic time convention, with the guess
cap enforced even on initial lengths.

\subsection{Extracting a hard function}

\begin{proof}[Proof of Theorem~\ref{thm:stage1}]
If $x\notin H$, soundness gives $p(C)\le s<(1+s)/2$ for every table $C$.
Thus $M$ has no false positives. For each sufficiently large $h$ the refuter,
run at $d=h^4$ on this one fixed competitor, must return
$x_h\in H$ with $M(x_h)=0$. Every perfectly accepting table $\Pi^*$ for $x_h$
has uniform error at least $\epsilon_0$ against every circuit within the guessed
budget. Indeed, a closer circuit would satisfy
\[
 p(C)>1-\kappa\epsilon_0=(1+s)/2
\]
by smoothness, giving an accepting guess.

For an arbitrary input $z$ of length $m$, set $h=\lfloor m/K\rfloor$ and run
the refuter at $d=h^4$. Use $\NP$ prefix queries to recover the lexicographically
first accepting choice string $w^*$ of length $2^h$ for $M_H(x_h)$.
The predicate asks whether a prefix can be completed to an accepting computation,
with $1^{2^h}$ supplied as part of the query. It is in $\NP$ by direct simulation.
There are at most $2^h+1$ queries of length $O(2^h)$. Form the canonical
proof in $2^{O(h)}$ time and output
\[
 f_m(z)=\Pi^*(x_h,w^*)[z_0,\ldots,z_{Kh-1}].
\]
Define the value to be zero on initial lengths or if extraction fails.
The overall time is $2^{O(m)}$ with an $\NP$ oracle.

We have $s_1(Kh)/(m\sqrt{\log m})\to1/(2\widehat C_0 q K)$
as $m\to\infty$ because $0\le m-Kh<K$. Take $a_1=1/(4\widehat C_0 qK)$.
Fixing the unused bits to any constants gives a $Kh$-input circuit still within
the guessed budget. Averaging its error over those bits completes the proof.
\end{proof}

\section{Unequal-block XOR amplification}
\label{sec:stage2}

The uniform distribution on a block will be written as a mixture with a small
hardcore component. The following quantitative version of the hardcore argument
\citep{Impagliazzo1995} specifies the cost of constructing the predictor that
would contradict constant error.

\begin{lemma}[A finite hardcore distribution]
\label{lem:hardcore}
Let $f\colon\{0,1\}^m\to\{0,1\}$, let $0<\epsilon_0,\eta<1/2$ be rational,
and put $\delta=\epsilon_0/2$. Choose the least odd integer
$t\ge\ln(2/\epsilon_0)/(2\eta^2)$. Let $\mathcal C$ be a nonempty finite class
of predictors and $\mathcal C^\pm$ consist of these predictors and their
complements. Suppose every majority of $t$ members of $\mathcal C^\pm$,
allowing repetition, has uniform error at least $\epsilon_0$.
Then there are rational probability distributions $H,G$ with
$U_m=\delta H+(1-\delta)G$ such that
\[
 \big|\Eop_{x\sim H}(-1)^{C(x)\oplus f(x)}\big|\le2\eta
 \qquad(C\in\mathcal C).
\]
For $B_2$-circuits of size at most $s_0$ the majority hypothesis follows from
uniform error at least $\epsilon_0$ for size $t(s_0+11)$.
\end{lemma}

\begin{proof}
Minimize over distributions $H$ with $H(x)\le 2^{-m}/\delta$ the maximum
agreement with $f$ among members of $\mathcal C^\pm$. This is a feasible bounded
linear program with rational data and a rational optimum and optimizer.
If the value is at most $1/2+\eta$, complement closure gives the absolute
correlation bound. Take $G=(U_m-\delta H)/(1-\delta)$.

Otherwise finite minimax, applied to the vertices of the distribution polytope,
gives a distribution $\mathcal D$ on $\mathcal C^\pm$ with expected agreement
strictly above $1/2+\eta$ against every feasible $H$. The set of $x$ where
$\PrOp_{C\sim\mathcal D}[C(x)=f(x)]\le1/2+\eta$ has fewer than $\delta 2^m$
points, since otherwise its uniform distribution would be feasible.
For each remaining $x$, the majority of $t$ independent samples errs with
probability at most $\exp(-2\eta^2 t)\le\epsilon_0/2$ by Hoeffding's
inequality. Its expected uniform error is strictly below
$\delta+\epsilon_0/2=\epsilon_0$, a contradiction for some fixed sample.

Complementation costs at most one binary gate. To count $t$ bits, in a
column of $u$ wires use full adders until one or two wires remain, and a
half adder if two remain. This leaves one bit and sends $\lfloor u/2\rfloor$
carries to the next column. There are $\sum_{j\ge1}\lfloor t/2^j\rfloor<t$
adders, each using at most five gates. Compare the sum with $(t+1)/2$
by scanning from the high bit, keeping equality and greater-than flags.
With a fixed threshold this takes at most five gates per bit, hence at most
$5t$ more. The cost is at most $t(s_0+1)+10t$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-b2}]
Use the language $f$ of Theorem~\ref{thm:stage1}. For $N\ge1$ define
\[
 k=\lfloor\log N\rfloor^2,\qquad
 m_i=\left\lfloor\frac{N}{i(i+1)}\right\rfloor\quad(1\le i\le k),\qquad
 L^*_N(x)=\bigoplus_{i=1}^k f_{m_i}(x^{(i)}).
\]
Use consecutive disjoint blocks starting at the first bit of $x$.
Indeed $\sum_i m_i\le N\sum_{i=1}^k(1/i-1/(i+1))=Nk/(k+1)$.
Unused bits do not affect $L^*$. Put $f_0=0$ and use zero for the empty XOR
and the empty input. There are $O(\log^2 N)$ evaluations of $f$ on lengths
at most $N$, so $L^*\in\E^{\NP}$.

\emph{Uniform choice of length.}
Take $\delta=\epsilon_0/2$ and choose $N$ sufficiently large that
\[
 2k(k+1)\le N,\qquad m_k\ge \sqrt N,\qquad
 (1-\delta)^k\le e^{-\delta\lfloor\log N\rfloor^2}<\tfrac14 N^{-1/3}.
\]
The first two follow from $k(k+1)=O((\log N)^4)=o(\sqrt N)$, including the
floor in $m_k$. The last follows since $\delta$ is a fixed positive constant.
Take $\sqrt N$ beyond the starting length of Theorem~\ref{thm:stage1}.
For any permitted $\gamma$ choose a rational
$\tilde\gamma\in[\gamma/2,\gamma]$ and set
$\eta_i=\min(1/2,\delta\tilde\gamma i/4)$.
These choices are used only to prove the estimate.

Fix a predictor $C$ of size $s_0\le c\gamma^2N\sqrt{\log N}$.
For now fix the unused bits arbitrarily. We will find a mixture
$U_{m_i}=\delta H_i+(1-\delta)G_i$ for each block such that \emph{every}
restriction of $C$ obtained by fixing the other blocks has absolute
correlation at most $2\eta_i$ with $f_{m_i}$ under $H_i$.
When $\eta_i=1/2$, take $H_i=G_i=U_{m_i}$, which suffices since absolute
correlation is at most one.

\emph{Budget for an unsaturated block.}
If $\eta_i<1/2$, the floor is at least half the unrounded block length.
Consequently
\begin{equation}
 \label{eq:cancel}
 \eta_i^2 m_i
 \ge \frac{\delta^2\tilde\gamma^2 N}{32}\frac{i}{i+1}
 \ge \frac{\delta^2\tilde\gamma^2 N}{64}
 \ge \frac{\delta^2\gamma^2 N}{256}.
\end{equation}
Let $t_i$ be the odd integer of Lemma~\ref{lem:hardcore}.
We have $t_i\le A_0/\eta_i^2$ for $A_0=\ln(2/\epsilon_0)/2+1$
by rounding up by less than two. Therefore
\[
 \frac{a_1m_i\sqrt{\log m_i}}{t_i}
 \ge \frac{a_1\delta^2}{256\sqrt 2\, A_0}\,\gamma^2 N\sqrt{\log N}.
\]
Choose $c$ at most half this last coefficient. Since $\gamma^2N\ge N^{1/3}$,
the remaining half absorbs 11 uniformly for all sufficiently large $N$.
Thus $t_i(s_0+11)\le a_1m_i\sqrt{\log m_i}$.
Apply Lemma~\ref{lem:hardcore} to all circuits of size at most $s_0$ on this
block. Fixing other inputs to constants preserves the size bound, so the same
$H_i$ works for every fixing.

\emph{The first hardcore block.}
Independently on each block use $H_i$ with probability $\delta$ and $G_i$
otherwise. This is the uniform product distribution. The event that $i$ is the
first block using $H_i$ has probability $\delta(1-\delta)^{i-1}$.
Conditional on this event and all other block values, block $i$ still has
distribution $H_i$. The other terms of the XOR only change the sign of its
correlation, so its absolute contribution conditional on this event is at most
$2\eta_i$. If no block uses $H_i$, use the bound one.
The same estimate holds after averaging over unused bits. Hence
\begin{align*}
 \big|\Eop_{U_N}(-1)^{C(x)\oplus L^*_N(x)}\big|
 &\le \sum_{i=1}^k\delta(1-\delta)^{i-1}2\eta_i+(1-\delta)^k\\
 &\le \frac{\tilde\gamma}{2}\delta^2\sum_{i=1}^k i(1-\delta)^{i-1}
       +(1-\delta)^k\\
 &\le \tilde\gamma/2+(1-\delta)^k<\tilde\gamma\le\gamma .
\end{align*}
The last line uses the finite identity
$\delta^2\sum_{i=1}^k i(1-\delta)^{i-1}
=1-(1-\delta)^k(1+k\delta)\le1$, obtained by subtracting consecutive partial sums,
and the choice of $N$. Agreement is therefore below $1/2+\gamma/2$, which
implies the claimed bound.
\end{proof}

\section{Scope of the Lean verification}
\label{sec:lean}

The \href{https://github.com/Zollicoff/public-cs-math-results/tree/main/AverageCase_Unrestricted_Circuits}{public repository}
contains the manuscript and the Lean~4.36.0 project with Mathlib v4.36.0.
The module \texttt{Lean4/ThreeSAT/\allowbreak AverageCaseAmplification.lean}
proves the finite correlation inequality for rational probability weights.
Its main theorem, \texttt{unequal\_block\_\allowbreak universal\_correlation}, assumes
the decompositions $D_i=\delta H_i+(1-\delta)G_i$ and a bound on the
absolute correlation of every coordinate restriction under $H_i$.
With $D_i=U_{m_i}$ and bias parameter $\tilde\gamma$, the conclusion is
the absolute correlation bound $\tilde\gamma/2+(1-\delta)^k$ used in
Section~\ref{sec:stage2}.

\begin{center}
\small
\begin{minipage}{\linewidth}
\captionsetup{hypcap=false}
\captionof{table}{Selected declarations in \texttt{ThreeSAT.AverageCaseAmplification}.}
\label{tab:lean-trace}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.42\linewidth}@{\hspace{0.025\linewidth}}>{\raggedright\arraybackslash}p{0.55\linewidth}@{}}
\toprule
Finite claim & Lean declaration\\
\midrule
Block lengths fit in $N$ & \texttt{unequal\_blocks\_sum\_le}\\
Weighted geometric sum & \texttt{geom\_arith\_sum\_eq}\\
Budget through $1/64$ in \eqref{eq:cancel} for $2i(i+1)\le N$ & \texttt{unequal\_block\_budget\_cancel}\\
XOR bound given coordinate estimates & \texttt{first\_hardcore\_block\_xor\_bound}\\
Bias schedule in the XOR bound & \texttt{unequal\_block\_universal\_correlation}\\
Leading coefficient of the counting exponent & \texttt{counting\_transfer\_margin}\\
Solution of the given gate recurrence & \texttt{f16\_8way\_recurrence\_closed\_form}\\
Scalar minimum for the three tests & \texttt{three\_branch\_minimax\_soundness}\\
$\sum_e k_e\le2\ell_{\rm cw}$ for a bounded histogram & \texttt{copy\_balancing\_total\_bound}\\
\bottomrule
\end{tabular}
\end{minipage}
\end{center}

In particular the copy-count lemma also analyzes rounding to the smallest
square. The additional minimum side length two and the consequent
$8\ell_{\rm cw}$ bound are justified in Section~\ref{subsec:compose}.
The verification covers neither a circuit model nor the construction of the
hardcore distributions. The verifier, the hierarchy application and witness
extraction, the minimax and majority argument, the asymptotic estimates and
the gate-basis extensions are mathematical arguments in this paper.
The counting hypotheses are external assumptions. Numerical checks of finite
parameters do not establish a universal starting length.

\appendix
\section{Extensions to the gate bases of Wu and Wang}
\label{app:extended}

\subsection{Models, assumptions and comparison}

Let $\mathcal U$ allow unbounded fan-in AND and OR, binary XOR and unary
NOT and COPY, with signed input edges and constants. Size counts all noninput
gates. Duplicate equal literals in AND and OR can be removed.

Let $\mathcal S$ augment $B_2$ by designated XOR and arbitrary symmetric gates.
Each designated gate has positive arity and its list has no duplicate signed
wire. Constants and negated inputs are allowed. Write $|C|$ for the number of
ordinary binary gates and charge
\[
 b(C)=\#\{\text{designated XOR gates}\}+
       \sum_{j\in\SYM(C)}\log(d_j+1),
\]
where the sum is over the other designated symmetric gates of arities $d_j$.
The number of designated gates is at most $b(C)$.
The description of a symmetric function contains its $d_j+1$ output bits
indexed by input weight.

\begin{definition}[General-density counting]
\label{def:gen-count}
For a constant $C_g>0$, assume an exact deterministic counter for 3-CNFs on
$v\ge4$ variables and $M$ clauses in time
\[
 (v+M)^{O(1)}\,2^{C_g v\log\log v/\sqrt{\log v}}.
\]
This is the general-density rate considered in
\citet{OpenAIETH2026,AnthropicETH2026}.
\end{definition}

\begin{definition}[Counting with designated gates]
\label{def:ww-count}
For constants $C_s,C'_s>0$, assume a deterministic algorithm counting
output-one inputs of $\mathcal S$-circuits in time
\[
 (V+L+2)^{O(1)}\,2^{C_s V/\sqrt{\log V}+C'_s b(C)},\qquad
 V=R+|C|\ge2,
\]
where $R$ is the number of inputs and $L$ is the description length.
For counting, lists may contain repeated occurrences when addresses have
been substituted. Charge their original lengths.
\end{definition}

We explain the last assumption in terms of the extension-ring counting
result stated by \citet[Theorems~4 and 8, Section~6.2]{WuWang2026}.
Introduce a variable for each gate, retaining one fixed-arity predicate per
binary gate and the output condition. With $e$ designated gates the mixed
system has $N_{\rm WW}=V+e$ variables and $m_0\le |C|+1$ hard predicates.
The affine rank $r$ is at most the number of designated XOR gates and
$B=\sum_{j\in\SYM(C)}\log(d_j+1)$, so $B+r\le b(C)$.
Each input has a unique consistent gate extension before imposing the output.
The structural parameter $s_{\rm WW}=N_{\rm WW}+m_0+2$ lies between $V$ and
$2V+b(C)+3$. Thus
$B+r+O(s_{\rm WW}/\sqrt{\log(s_{\rm WW}+2)})$
is bounded by the exponent in Definition~\ref{def:ww-count} after adjusting constants.
The repeated-input convention is important when several address bits are
the same wire. This paper uses the resulting counting guarantee conditionally.

\begin{theorem}[Simultaneous prediction bounds]
\label{thm:main-extended}
Fix any nonempty selection of the assumptions in
Definitions~\ref{def:sparse-count}, \ref{def:gen-count} and \ref{def:ww-count}.
If these assumptions hold, there is \emph{one} $L^*\in\E^{\NP}$ satisfying
all the corresponding conclusions for every sufficiently large $N$ and all
$\gamma\in[N^{-1/3},1/2)$. The sparse conclusion is Theorem~\ref{thm:main-b2}.
The other two conclusions each give agreement below $1/2+\gamma$ under $U_N$,
with the following respective budgets for positive constants $c_2,c_3,c'_3$.
\begin{enumerate}
 \item Under Definition~\ref{def:gen-count}, for $\mathcal U$ the size is at most
 $c_2\gamma^2 N\sqrt{\log N}/\log\log N$.
 \item Under Definition~\ref{def:ww-count}, for $\mathcal S$ the budgets are
 $|C|\le c_3\gamma^2N\sqrt{\log N}$ \emph{and} $b(C)\le c'_3\gamma^2N$
 simultaneously.
\end{enumerate}
\end{theorem}

\paragraph{What changes from the infinitely-often bounds.}
Theorems~1 and~2 of \citet{WuWang2026} concern \emph{exact} computation at
\emph{infinitely many} lengths. For $\mathcal U$ their lower bound is
$\Omega(N\sqrt{\log N}/\log\log N)$. For $\mathcal S$, subject to their
extension-ring premise, it is $\Omega(N\sqrt{\log N})$ gates when
$b(C)\le\delta' N$ for a sufficiently small constant $\delta'>0$.
Counting all gates instead of binary gates changes the count by at most
$b(C)$. Theorem~\ref{thm:main-extended} has the corresponding scales at fixed
positive bias, conditional on the stated counters, and bounds \emph{prediction}
at \emph{every sufficiently large} length. At smaller biases the size and
designated-gate allowances both scale by $\gamma^2$. A predictor for the
second model must exceed at least one of the two allowances to reach the
specified agreement. The theorem gives no separate lower bound on the
number of designated gates used by an unrestricted-size circuit.

\subsection{One competitor and one language}

\begin{proof}[Proof of Theorem~\ref{thm:main-extended}]
Use the same hierarchy language $H$. Enlarge the competitor
of Section~\ref{sec:stage1} by two bits selecting a model, rejecting invalid
or disabled tags. Use the sparse cutoff $s_1$ when enabled.
For enabled additional models choose positive integer upper bounds
$\widehat C_g,\widehat C_s,\widehat C'_s$ on the respective counting constants.
With $L(m)$ as in Section~\ref{sec:stage1}, take
\begin{align*}
 s_2(m)&=\left\lfloor\frac{m L(m)}
 {6\widehat C_g q K\lceil\log\log m\rceil}\right\rfloor,\\
 s_3(m)&=\left\lfloor\frac{m L(m)}{4\widehat C_s q K}\right\rfloor,\qquad
 b_3(m)=\left\lfloor\frac{m}{4\widehat C'_s q K}\right\rfloor .
\end{align*}
The machine checks $|C|\le s_2(m)$ in $\mathcal U$, and both
$|C|\le s_3(m)$ and $b(C)\le b_3(m)$ in $\mathcal S$.
All cutoffs are integer-computable. In particular $\lceil\log\log m\rceil$
is the least $j\ge0$ with $2^{2^j}\ge m$ for large $m$.
If $e_\oplus$ is the number of designated XOR gates, check the last budget by
$2^{e_\oplus}\prod_j(d_j+1)\le 2^{b_3(m)}$ with exact integers.

There are $O(h\sqrt{\log h})$ inputs and gates in total. For a large gate,
use a bit mask on signed preceding wires and constants, with a symmetric
truth table where needed. The topological order, gate types, bounded input
indices, masks and tables together take $O(h^2\log h)=o(h^4)$ guess bits.
Enforce a fixed description length cap before parsing. The counter for each
selected model is deterministic.

\emph{The $\mathcal U$ branch.}
Each binary gate of the verifier can be realized by at most three allowed
gates. Constant and unary functions, XOR and its complement, and a conjunction
or disjunction of signed inputs cover all binary truth tables. Thus
$g_\sigma\le q s_2(Kh)+3|A_{x,\sigma}|$.
By \citet[Lemma~7]{WuWang2026}, the count is the difference of two ordinary
3-CNF counts. To see the variable bound, start with one variable per gate.
Each AND or OR definition has at most one long clause. For each long clause
introduce a selector which, when set, forces every literal of that clause
false by binary implications. For a fixed assignment the signed sum over the
selector equals one minus the indicator that the clause is false. Taking
the product leaves exactly the satisfying assignments of the original formula.
Separate even from odd selector parity by a uniquely extended binary XOR chain,
using at most one additional variable per selector. With no selectors the odd
count is zero. Keep declared variables in both counts. This uses polynomially
many clauses and at most
\[
 R+3g_\sigma\le
 \left(\frac1{2\widehat C_g}+o(1)\right)
 \frac{h\sqrt{\log h}}{\log\log h}
\]
variables per formula by Theorem~\ref{thm:pcp}(5). Both counts have at least
$R$ declared variables, so the ratios of their logarithms to $\log h$ and of
their iterated logarithms to $\log\log h$ tend to one. Two calls to the
counter and exact subtraction take time at most $2^{(1/2+o(1))h}$.

\emph{The $\mathcal S$ branch.}
The verifier uses ordinary binary gates only. For the composed circuit
$V\le R+q s_3(Kh)+|A_{x,\sigma}|$ and $b\le q b_3(Kh)$, keeping all input
occurrences after substitution. Its description length is polynomial in $h$.
In Definition~\ref{def:ww-count} the first exponent term is at most
$(1/4+o(1))h$ and the second is at most $h/4$.
This again fits the hierarchy time bound.

\emph{Common extraction and amplification.}
Each tag uses exactly the test \eqref{eq:accept}. No tag accepts a no-instance.
Consequently the refuter for the \emph{combined} machine returns a single
yes-instance missed by all tags, and its canonical proof is hard for all
enabled models. The choice of machine, and hence of $L^*$, may depend on
which counting algorithms are given. It is fixed across biases and models
in that selection.

Coordinate restrictions preserve the budgets. For $\mathcal U$, delete duplicate
literals if needed. For $\mathcal S$, remove fixed inputs of a symmetric gate
and shift its table by the number of fixed ones. For a designated XOR, absorb
the fixed parity in the output sign, equivalently by flipping one surviving
input sign. If both signs of a wire occur, first remove that pair, which
contributes one. Replace gates with no surviving inputs by constants and
propagate these changes in topological order. Retain all remaining gate outputs
as distinct wires. These operations introduce no duplicate signed wires
and never increase either charge.

Thus the padding and averaging of Section~\ref{sec:stage1} give the same
$\epsilon_0$ for $\mathcal U$ at size $a_2m\sqrt{\log m}/\log\log m$ and
for $\mathcal S$ at binary size $a_3m\sqrt{\log m}$ and budget $a'_3m$.
One can take $a_2=1/(12\widehat C_g q K)$,
$a_3=1/(8\widehat C_s q K)$ and $a'_3=1/(8\widehat C'_s q K)$
by the same limiting ratios as for $s_1$.

Use the same blocks and XOR as in Section~\ref{sec:stage2}.
In $\mathcal U$ a majority of complemented or original circuits of size
$s_0$ costs at most $t_i(s_0+31)$ by the binary simulation.
In $\mathcal S$ it costs at most $t_i(s_0+11)$ binary gates and $t_i$
times the original exceptional allowance. Equation~\eqref{eq:cancel},
$t_i\le A_0/\eta_i^2$ and $m_i\ge\sqrt N$ give, on unsaturated blocks,
\begin{align*}
 \frac{a_2m_i\sqrt{\log m_i}}{t_i\log\log m_i}
 &\ge \frac{a_2\delta^2}{256\sqrt{2} A_0}
       \frac{\gamma^2N\sqrt{\log N}}{\log\log N},\\
 \frac{a_3m_i\sqrt{\log m_i}}{t_i}
 &\ge \frac{a_3\delta^2}{256\sqrt{2} A_0}\gamma^2N\sqrt{\log N},\qquad
 \frac{a'_3m_i}{t_i}\ge \frac{a'_3\delta^2}{256 A_0}\gamma^2N .
\end{align*}
Taking half of the respective coefficients leaves room for the fixed
overheads since $\gamma^2 N\ge N^{1/3}$. The same finite mixture argument
now gives the asserted agreement bounds.
\end{proof}

\section*{Disclosure of AI assistance}

The authors used Google's Gemini and OpenAI's GPT and Codex models for proof
exploration, mathematical review, literature checks, Lean formalization,
numerical checks and manuscript revision. Section~\ref{sec:lean} describes the
scope of formal verification. The authors take responsibility for the content.

\clearpage
\bibliographystyle{plainnat}
\bibliography{references}
\end{document}